\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[top=30truemm,bottom=30truemm,left=25truemm,right=25truemm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[nomath]{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[unicode,hidelinks,
  pdftitle={Transcendence of automatic continued fractions in positive characteristic},
  pdfauthor={Tomohiro Ooto}]{hyperref}
\usepackage{bookmark}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem*{problem}{Problem}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\NN}{\Z_{\ge0}}
\newcommand{\Ki}{K_\infty}
\newcommand{\A}{\mathcal A}
\newcommand{\xx}{\mathbf x}
\newcommand{\dd}{\deg_T}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\tm}[1]{Theorem~\ref{#1}}
\newcommand{\lm}[1]{Lemma~\ref{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title[Automatic continued fractions in positive characteristic]
  {Transcendence of automatic continued fractions in positive characteristic}
\author{Tomohiro Ooto}
\email{ooto.tomohiro@gmail.com}
\date{}

\begin{document}
\begin{abstract}
Let $b\ge2$ be an
integer multiplicatively independent of $p$. We prove that a Laurent
series in $\F_q((T^{-1}))$ is transcendental over $\F_q(T)$ if its
sequence of partial quotients is $b$-automatic and is not ultimately
periodic. In particular, when $p$ is odd, the Thue--Morse and
period-doubling continued fractions are transcendental for any two
distinct nonconstant polynomials in $\F_q[T]$.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Let $\F_q$ be a finite field of characteristic $p$. Put $K=\F_q(T)$ and
$\Ki=\F_q((T^{-1}))$. For a nonzero Laurent series
\[
 x=\sum_{n=N}^{\infty}x_nT^{-n},
 \qquad N\in\mathbb Z,\quad x_n\in\F_q,\quad x_N\ne0,
\]
we set $v(x)=N$ and $|x|=q^{-v(x)}$. We also put $v(0)=+\infty$,
$|0|=0$ and $\dd 0=-\infty$.
Let $\alpha\in\Ki\setminus K$ satisfy $|\alpha|<1$. Consider its
Laurent series and continued fraction expansions
\begin{equation}\label{alpha}
 \alpha=\sum_{n\ge1}c_nT^{-n}=[0;a_1,a_2,\ldots]
 =\cfrac{1}{a_1+\cfrac{1}{a_2+\ddots}},
\end{equation}
where $c_n\in\F_q$, $a_n\in\F_q[T]$ and $\dd a_n\ge1$.

For an integer $b\ge2$, a sequence $(u_n)_{n\ge1}$ is $b$-automatic
if a finite automaton reads the base-$b$ expansion of $n$, starting
with the most significant digit, and outputs $u_{n+1}$ for every
$n\ge0$ (see Definition~\ref{automatic}). In particular, such a
sequence takes only finitely many values.
By a theorem of Christol~\cite{Ch} and Christol, Kamae, Mendès France
and Rauzy~\cite{CKMR}, $\alpha$ is algebraic over $K$ if and only if
the sequence of coefficients $(c_n)_{n\ge1}$ is $p$-automatic.

How is the automaticity of the sequence of partial quotients
$(a_n)_{n\ge1}$ related to the algebraicity of $\alpha$?
Since $\F_q$ is finite, the partial quotients take only finitely many
values if and only if their degrees are bounded.
In 1976, Baum and Sweet~\cite{BS} gave the first example of a cubic
Laurent series whose partial quotients have bounded degree.
The unique solution $f$ of $Tf^3+f+T=0$ in $\F_2((T^{-1}))$ has
polynomial part $1$, and its subsequent partial quotients all belong to
$\{T,T+1,T^2,T^2+1\}$ (see Mkaouar~\cite{Mk}).
Mendès France asked whether an irrational algebraic Laurent series
with only finitely many distinct partial quotients must have a
$p$-automatic sequence of partial quotients~\cite{Mk}.

Several examples in odd characteristic suggested an affirmative answer.
In 1986, for each prime $p\ge5$, Mills and Robbins~\cite{MR} constructed
an algebraic Laurent series of degree at least three with partial
quotients of the form $\lambda_nT$, where $\lambda_n\in\F_p^\times$.
In 1988, Allouche~\cite{All} proved that the sequence
$(\lambda_n)_{n\ge1}$ is $p$-automatic.
Allouche, Bétréma and Shallit~\cite{ABS} considered one of the quartic
Laurent series constructed by Mills and Robbins~\cite{MR} in
characteristic $3$. They showed that its partial quotients are linear
polynomials and form a $3$-automatic sequence.
In 1995, however, Mkaouar~\cite{Mk} proved that the sequence of partial
quotients of the cubic Laurent series of Baum and Sweet is not
$k$-automatic for any integer $k\ge2$.

Our main result is the following.

\begin{thm}\label{A}
Let $b\ge2$ be an integer multiplicatively independent of $p$, and let
$\mathbf a=a_1a_2\cdots$ be a sequence of nonconstant polynomials in
$\F_q[T]$. If $\mathbf a$ is $b$-automatic and not ultimately periodic,
then $\alpha=[0;a_1,a_2,\ldots]$ is transcendental over $K$.
\end{thm}

Recall that $b$ and $p$ are multiplicatively independent if there are
no positive integers $s,t$ such that $b^s=p^t$. Since $p$ is prime,
this is equivalent to saying that $b$ is not a power of $p$.
The exclusion of ultimately periodic sequences is necessary, since
$\alpha$ is quadratic over $K$ if and only if $\mathbf a$ is
ultimately periodic.

For comparison, let $P(n)$ denote the number of distinct blocks of
length $n$ in a sequence. Bugeaud~\cite[Theorem~1.1]{Bug} proved that
$P(n)/n\to+\infty$ for the partial quotients of any real algebraic
number of degree at least three. By a theorem of Cobham,
$P(n)=O(n)$ for every automatic sequence (see \cite[Section~1]{Bug}).
Thus a real irrational number with automatic partial quotients is
quadratic or transcendental~\cite[Theorem~1.2]{Bug}.

For distinct nonconstant polynomials $A,B\in\F_2[T]$, Hu and
Han~\cite{HH} conjectured that the Thue--Morse and period-doubling
continued fractions on $A,B$ both have degree four over $\F_2(T)$.
They proved this for the former when $\dd A+\dd B\le7$ and for
the latter when $(A,B)=(T^3,T^2+T+1)$. For arbitrary $A,B$,
Bugeaud and Han~\cite[Theorem~2.1]{BH} settled the Thue--Morse case
and Hu and Lasjaunias~\cite[Theorem~1.1 and Remark~1]{HL} the
period-doubling case.

We now take two distinct nonconstant polynomials $A,B\in\F_q[T]$ and
write $AB$ for the word consisting of $A$ followed by $B$. We extend
substitutions from letters to words by concatenation.
Define the substitution $\mu$ by
\[
 \mu(A)=AB,\qquad \mu(B)=BA.
\]
The Thue--Morse sequence is the fixed point of $\mu$ beginning with $A$,
\[
 \mathbf t=\mu^\infty(A)=ABBABAABBAABABBA\cdots .
\]
Similarly, define the substitution $\sigma$ by
\[
 \sigma(A)=AB,\qquad \sigma(B)=AA.
\]
The period-doubling sequence is the fixed point of $\sigma$ beginning with $A$,
\[
 \mathbf d=\sigma^\infty(A)=ABAAABABABAAABAA\cdots .
\]
Both sequences are $2$-automatic, and neither is ultimately periodic
(see \cite[Section~1]{BH} and \cite[Section~1]{HL}).
Applying \tm{A} with $b=2$, we obtain the following corollary.

\begin{cor}\label{tmd}
Suppose that $p\ne2$, and let $A,B\in\F_q[T]$ be distinct nonconstant
polynomials. Then the continued fractions whose sequences of partial
quotients are $\mathbf t$ and $\mathbf d$ are both transcendental over $K$.
\end{cor}

Now put $\alpha=[0;a_1,a_2,\ldots]$.
Suppose that $\mathbf a$ is $b$-automatic and not ultimately periodic.
If $\alpha$ is algebraic over $K$, then $b=p^m$ for some integer
$m\ge1$ by \tm{A}. A sequence is $p^m$-automatic if and only if it is
$p$-automatic~\cite[Theorem~6.6.4]{AS}.
Hence, $\mathbf a$ is $p$-automatic.

For every prime $p$, there are algebraic Laurent series of degree at
least three whose sequences of partial quotients are $p$-automatic.
For $p\ge5$, these include the examples of Mills and Robbins studied
by Allouche. For $p=3$, we have the quartic example studied by
Allouche, Bétréma and Shallit. For $p=2$, the Thue--Morse and
period-doubling continued fractions provide such examples.
This suggests the following problem.

\begin{problem}
Which $p$-automatic sequences of nonconstant polynomials in $\F_q[T]$ are
the sequences of partial quotients of algebraic Laurent series?
\end{problem}

We conclude this section with a result on repetitions that we use
to prove \tm{A}. From now on, let $\A$ be a finite set of nonconstant
polynomials in $\F_q[T]$, let $\mathbf a=a_1a_2\cdots$ be an infinite
word over $\A$ and put $\alpha=[0;a_1,a_2,\ldots]$.
Here $\mathbf a$ need not be automatic.
Put $D_0=0$, $D_n=\sum_{t=1}^n\dd a_t$ and
$d_0=\max_{a\in\A}\dd a$. For integers $1\le i<j$ and $\ell\ge1$
satisfying
\begin{equation}\label{match}
 a_i\ne a_j,\qquad a_{i+t}=a_{j+t}\quad(1\le t\le\ell),\qquad
 a_{i+\ell+1}\ne a_{j+\ell+1},
\end{equation}
the same word of length $\ell$ occurs at positions $i+1$ and $j+1$.
Write $E=D_{i+\ell}-D_i=D_{j+\ell}-D_j$ for the sum of the degrees
of its letters.

For positive quantities $U,V$, we write $U\asymp V$ if
\[
 c_1V\le U\le c_2V
\]
for some positive constants $c_1,c_2$. We write $U\asymp_a V$
when the constants depend only on $a$.

\begin{thm}\label{rep}
Suppose that $\alpha$ is algebraic over $K$ and fix constants $0<c<C$.
There exist a finite set $\Lambda\subset\Q_{>0}$ and positive constants
$C_0,H_0$, all depending only on $\alpha,\A,c,C$, with the following
property. For any $H\ge H_0$ and any triple $(i,j,\ell)$ satisfying
\eqref{match} and
\begin{equation}\label{comp}
 i,\ j-i,\ \ell\in[cH,CH],
\end{equation}
define the six sums of degrees by
\begin{equation}\label{six}
 (\Delta_1,\ldots,\Delta_6)
 =(D_i,\,D_j,\,D_j-D_i,\,D_i+E,\,D_j+E,\,D_i+D_j+E).
\end{equation}
Then there exist $r\in\{1,\ldots,6\}$, $\rho\in\Lambda$ and $m\in\NN$
such that
\[
 |\Delta_r-\rho p^m|\le C_0,\qquad p^m\asymp_{\alpha,\A,c,C} H.
\]
\end{thm}

In the real case, Bugeaud~\cite{Bug} constructed four linear forms
from two occurrences of the same finite word and used Schmidt's
Subspace Theorem to give a sufficient condition for transcendence.
In positive characteristic, versions of the Subspace Theorem were proved
by Bell~\cite{Bell} and by Bugeaud and Hu~\cite{BuHu}.
In this paper, we use the result of Bugeaud and Hu.

The index $r$ in \tm{rep} may vary from one repetition to the next.
For a $b$-automatic sequence that is not ultimately periodic,
we choose repetitions at scales $H=b^{k_0+nh}$, $n\ge0$, so that
all six ratios $\Delta_r/H$ tend to positive limits as $n\to\infty$
(\lm{repeat}). If $\alpha$ is algebraic, the finiteness of $\Lambda$
then leaves only finitely many possible limit points for $\log_p H$
modulo one. As we show in \lm{geom}, this implies that $b$ and $p$
are multiplicatively dependent.

\section{Preliminaries}\label{rowsec}

We first recall some identities for continued fractions. We then
state the version of the Subspace Theorem that we need and derive
two lemmas for comparing valuations.

Put
\begin{equation}\label{matrix}
 M_n=\prod_{t=1}^n\begin{pmatrix}a_t&1\\1&0\end{pmatrix}
 =\begin{pmatrix}q_n&r_n\\p_n&t_n\end{pmatrix},\qquad M_0=I.
\end{equation}
Then $p_n/q_n=[0;a_1,\ldots,a_n]$ and $\det M_n=(-1)^n$.
We have $q_0=1$ and $p_0=0$, and we put $q_{-1}=0$ and $p_{-1}=1$.
For $n\ge1$, the second column of $M_n$ is the first column of
$M_{n-1}$. Thus $r_n=q_{n-1}$ and $t_n=p_{n-1}$ for all $n\ge0$.
Taking the first column of the product in \eqref{matrix}, we obtain
\[
 q_n=a_nq_{n-1}+q_{n-2},\qquad p_n=a_np_{n-1}+p_{n-2}\qquad(n\ge1).
\]
It follows by induction that $\dd q_n=D_n$ and
$\dd p_n=D_n-\dd a_1$ for $n\ge1$.

From $\det M_n=(-1)^n$, we obtain
\[
 \left|\frac{p_n}{q_n}-\frac{p_{n-1}}{q_{n-1}}\right|=q^{-D_n-D_{n-1}} .
\]
The right-hand side decreases strictly to zero. By the ultrametric
inequality, the convergents have a limit $\alpha$ and
$|\alpha-p_n/q_n|=q^{-D_n-D_{n+1}}$.

For $n\ge0$, put
\[
 \beta_n=[a_{n+1};a_{n+2},\ldots],\qquad
 \gamma_n=q_{n-1}/q_n,\qquad \delta_n=\alpha q_n-p_n.
\]
Since $\beta_n=a_{n+1}+1/\beta_{n+1}$,
$\gamma_n=1/(a_n+\gamma_{n-1})$ for $n\ge1$ and $\gamma_0=0$,
we have $|\beta_n|=|a_{n+1}|>1>|\gamma_n|$.
By \eqref{matrix},
\begin{equation}\label{tails}
 \begin{aligned}
 \alpha&=\frac{p_n\beta_n+p_{n-1}}{q_n\beta_n+q_{n-1}},&
 \alpha q_{n-1}-p_{n-1}&=-\delta_n\beta_n,\\
 \delta_n&=\frac{q_np_{n-1}-p_nq_{n-1}}{q_n\beta_n+q_{n-1}}
 =\frac{(-1)^n}{q_n(\beta_n+\gamma_n)},&
 v(\delta_n)&=D_n+\dd a_{n+1}.
 \end{aligned}
\end{equation}

We now state the result of Bugeaud and Hu for a finite field of
constants, with the normalization $|T|=q$.
For $n\ge2$, we define the height of a nonzero column vector
$\xx=(x_1,\ldots,x_n)^{\mathsf T}\in\F_q[T]^n$ by
\[
 H(\xx)=\max_{1\le j\le n}\dd x_j.
\]
Let $F$ be a finite extension of $K$. Consider row vectors
$C(m)=(C_1(m),\ldots,C_n(m))$ with entries
\begin{equation}\label{bhrow}
 C_j(m)=\sum_{\nu=1}^{r_j} A_{j\nu}B_{j\nu}^{\,p^m},
 \qquad A_{j\nu},B_{j\nu}\in F,\quad m\in\NN.
\end{equation}
Keeping $r_j,A_{j\nu},B_{j\nu}$ fixed and varying $m$, we obtain
a family of row vectors. Whenever $C(m)\ne0$, the equation
$C(m)\xx=0$ defines a hyperplane.

\begin{thm}[Bugeaud--Hu {\cite[Theorem~1.3]{BuHu}}]\label{bh}
Let $L_1,\ldots,L_n$ be linear forms in $n$ variables, linearly
independent over $\Ki$, with coefficients in $\Ki$ algebraic over
$K$. For every $\varepsilon>0$, there exist a positive constant
$\eta$, a finite Galois extension $F/K$ and finitely many families
$C^{(1)},\ldots,C^{(N)}$ of the form \eqref{bhrow} with the following
properties.
\begin{enumerate}
\item For each $s=1,\ldots,N$, we have $C^{(s)}(m)\in K^n$ for all
$m\in\NN$ and $C^{(s)}(m)\ne0$ for all sufficiently large $m$.
\item Let $\xx\in\F_q[T]^n\setminus\{0\}$ have sufficiently large
height $H(\xx)$ and suppose that
\[
 \prod_{i=1}^n |L_i(\xx)|\le q^{-\varepsilon H(\xx)}.
\]
Let $m$ be the unique integer satisfying
\begin{equation}\label{scale}
 p^m\le\eta H(\xx)<p^{m+1}.
\end{equation}
Then there exists $s\in\{1,\ldots,N\}$ such that
\[
 C^{(s)}(m)\xx=\sum_{j=1}^n C_j^{(s)}(m)x_j=0 .
\]
\end{enumerate}
\end{thm}

The families $C^{(1)},\ldots,C^{(N)}$ are independent of $\xx$.
By \eqref{scale}, the height $H(\xx)$ alone determines $m$.
The index $s$ for which $C^{(s)}(m)\xx=0$ may, however, vary
among points of the same height.

In Section~\ref{repsec} we shall compare the valuations of the
$L_i(\xx)$. We therefore rewrite the linear relation among
$x_1,\ldots,x_n$ in \tm{bh} as a relation among
$L_1(\xx),\ldots,L_n(\xx)$.
Write $L_i(\xx)=\sum_{j=1}^n\ell_{ij}x_j$, let $M=(\ell_{ij})$
and put $\mathcal O_\infty=\{x\in\Ki:v(x)\ge0\}$.

\begin{lem}\label{height}
Let $L_1,\ldots,L_n$ be as in \tm{bh}. Suppose that all entries
of $M$ and $M^{-1}$ belong to $\mathcal O_\infty$. Then for every
$\xx\in\F_q[T]^n\setminus\{0\}$ we have
\begin{equation}\label{heightid}
 H(\xx)=\max_{1\le i\le n}\{-v(L_i(\xx))\}.
\end{equation}
Furthermore, fix positive constants $\delta_1,\delta_2,\delta_3$.
There exist a finite extension $E_0$ of $\Ki$ and finitely many
functions of $Q=p^m$ $(m\in\NN)$ taking values in $E_0^n$,
\[
 c^{(s)}(Q)=\bigl(c_1^{(s)}(Q),\ldots,c_n^{(s)}(Q)\bigr)
 \quad(1\le s\le N),
\]
with the following properties. Each entry has the form
\[
 c_i^{(s)}(Q)=\sum_{\nu=1}^r A_\nu B_\nu^Q,\qquad A_\nu,B_\nu\in E_0,
\]
where $r,A_\nu,B_\nu$ depend on $s$ and $i$ but not on $Q$.

For every sufficiently large real number $R$ and every nonzero
$\xx\in\F_q[T]^n$ satisfying
\begin{equation}\label{gain}
 \delta_1 R\le \max_{1\le i\le n}\{-v(L_i(\xx))\}\le\delta_2 R,\qquad
 \sum_{i=1}^n v(L_i(\xx))\ge\delta_3 R,
\end{equation}
there exist $Q=p^m\asymp R$, with implied constants independent of $\xx$
and $R$, and $s\in\{1,\ldots,N\}$ such that
\begin{equation}\label{rel}
 \sum_{i=1}^n c_i^{(s)}(Q)L_i(\xx)=0,\qquad c^{(s)}(Q)\ne0.
\end{equation}
The field $E_0$ and the functions $c^{(1)},\ldots,c^{(N)}$ are
independent of $\xx$ and $R$. The choice of $Q$ and $s$ may depend
on both.
\end{lem}

\begin{proof}
Since all entries of $M$ and $M^{-1}$ have absolute value at most $1$,
\[
 \begin{aligned}
 |L_i(\xx)|&=\left|\sum_{j=1}^n\ell_{ij}x_j\right|\le\max_j|x_j|,\\
 |x_j|&=\left|\sum_{i=1}^n(M^{-1})_{ji}L_i(\xx)\right|\le\max_i|L_i(\xx)|.
 \end{aligned}
\]
Thus $q^{H(\xx)}=\max_j|x_j|=\max_i|L_i(\xx)|$, which proves
\eqref{heightid}. By \eqref{gain}, we have
$\delta_1 R\le H(\xx)\le\delta_2 R$ and
\[
 \prod_{i=1}^n |L_i(\xx)|=q^{-\sum_{i=1}^n v(L_i(\xx))}
 \le q^{-\delta_3 R}\le q^{-(\delta_3/\delta_2)H(\xx)} .
\]
Apply \tm{bh} with $\varepsilon=\delta_3/\delta_2$.
For the integer $m$ determined by \eqref{scale}, we have
\[
 \eta\delta_1 R/p\le\eta H(\xx)/p<Q=p^m\le\eta H(\xx)\le\eta\delta_2 R,
\]
so that $Q\asymp R$. As $R\to\infty$, we have $m\to\infty$.
Since there are only finitely many families, all the rows
$C^{(s)}(m)$ are nonzero for sufficiently large $R$.

For each $s$, set $c^{(s)}(Q)=C^{(s)}(m)M^{-1}$.
Choose $s$ such that $C^{(s)}(m)\xx=0$, as in \tm{bh}.
Since the $i$th entry of $M\xx$ is $L_i(\xx)$, we obtain
\[
 \sum_{i=1}^n c_i^{(s)}(Q)L_i(\xx)
 =c^{(s)}(Q)M\xx=C^{(s)}(m)\xx=0 .
\]
Moreover, $c^{(s)}(Q)M=C^{(s)}(m)\ne0$, which proves \eqref{rel}.

It remains to express the entries of $c^{(s)}(Q)$ in the required form.
The factors in \eqref{bhrow} belong to $F$, whereas the entries of
$M^{-1}$ belong to $\Ki$. Embed $F$ in $\overline{\Ki}$ over $K$,
denote its image again by $F$ and let $E_0=\Ki F$ be the compositum.
Since $F/K$ is finite, so is $E_0/\Ki$.

For the $s$th family, denote the data in \eqref{bhrow} by
$r_j^{(s)},A_{j\nu}^{(s)},B_{j\nu}^{(s)}$. Multiplying $C^{(s)}(m)$
by the $i$th column of $M^{-1}$ and using \eqref{bhrow}, we obtain
\[
 \begin{aligned}
 c_i^{(s)}(Q)
 &=\sum_{j=1}^n C_j^{(s)}(m)(M^{-1})_{ji}\\
 &=\sum_{j=1}^n\sum_{\nu=1}^{r_j^{(s)}}
 \bigl((M^{-1})_{ji}A_{j\nu}^{(s)}\bigr)\bigl(B_{j\nu}^{(s)}\bigr)^Q .
 \end{aligned}
\]
Both $(M^{-1})_{ji}A_{j\nu}^{(s)}$ and $B_{j\nu}^{(s)}$ belong to
$E_0$ and are independent of $Q$. Thus the list of functions
$c^{(1)},\ldots,c^{(N)}$ is independent of $\xx$ and $R$.
\end{proof}

In the sum defining $c_i^{(s)}(Q)$, the terms of least valuation
may cancel. The next lemma gives the leading term of each nonzero
coefficient even in the presence of cancellation.
To apply it to \lm{height}, we take
\[
 \mathcal I=\{1,\ldots,N\}\times\{1,\ldots,n\}
\]
and put $c_\iota(Q)=c_i^{(s)}(Q)$ for $\iota=(s,i)$.
We then have a uniform error bound for all entries, even if the
index $s$ varies with $Q$.

\begin{lem}\label{row}
Extend $v$ to a finite extension $E_0$ of $\Ki$.
Let $\pi$ be a uniformizer of $E_0$ and let $e$ be the ramification
index of $E_0/\Ki$. Thus $v(\pi)=1/e$, and we put $|x|=q^{-v(x)}$.
Let $\mathcal I$ be a finite set. For each $\iota\in\mathcal I$,
fix a positive integer $r_\iota$ and elements
$A_{\iota\nu},B_{\iota\nu}\in E_0$ $(1\le\nu\le r_\iota)$, and put
\[
 c_\iota(Q)=\sum_{\nu=1}^{r_\iota} A_{\iota\nu} B_{\iota\nu}^{Q},
 \qquad Q=p^m,\quad m\in\NN.
\]

There exist a finite set $\mathcal S\subset\Z\times E_0^\times$
and constants $C_*\ge0$ and $Q_0>0$ with the following property.
For every $Q=p^m\ge Q_0$ and every $\iota\in\mathcal I$ such that
$c_\iota(Q)\ne0$, one can choose
$(u_\iota(Q),U_\iota(Q))\in\mathcal S$ so that, on writing
\[
 \varepsilon_\iota(Q)=\pi^{-u_\iota(Q)Q}c_\iota(Q)-U_\iota(Q),
\]
we have
\begin{equation}\label{lead}
 \begin{aligned}
 |\varepsilon_\iota(Q)|&\le q^{(C_*-Q)/e},\\
 v(c_\iota(Q))&=\frac{u_\iota(Q)}{e}Q+v(U_\iota(Q)).
 \end{aligned}
\end{equation}
\end{lem}

\begin{proof}
Put $\ord(x)=e\cdot v(x)$ for $x\in E_0^\times$ and $\ord(0)=+\infty$.
Let $k_{E_0}$ be the residue field of $E_0$ and put $P=\#k_{E_0}=p^f$.
Every element of $k_{E_0}$ is a simple root of $X^P-X$ and hence lifts
uniquely, by Hensel's lemma, to a root in the valuation ring.
These roots form a subfield of $E_0$, since they are the elements
fixed by the map $x\mapsto x^P$. We identify this subfield with $k_{E_0}$.

If all the $A_{\iota\nu}$ are zero, then $c_\iota(Q)=0$ for all $\iota$ and $Q$, so there is nothing to prove.
Otherwise, let $C_1,\ldots,C_l$ be a basis of the $k_{E_0}$-vector space
spanned by all the $A_{\iota\nu}$ as $\iota$ and $\nu$ vary.
Write $A_{\iota\nu}=\sum_{j=1}^l a_{\iota j\nu}C_j$ with
$a_{\iota j\nu}\in k_{E_0}$. Since the map $x\mapsto x^Q$ is a bijection
of $k_{E_0}$, we may put
\[
 D_{\iota j}(Q)=\sum_{\nu=1}^{r_\iota} a_{\iota j\nu}^{1/Q}B_{\iota\nu}
 \qquad(1\le j\le l).
\]
By the additivity of the $Q$th power map,
\[
 c_\iota(Q)=\sum_{j=1}^l C_j D_{\iota j}(Q)^Q.
\]
Since $\mathcal I$ and $k_{E_0}$ are finite, the tuple
$(D_{\iota 1}(Q),\ldots,D_{\iota l}(Q))$ takes only finitely many
values as $\iota$ and $Q$ vary.

Suppose that $c_\iota(Q)\ne0$ and put
$u_\iota(Q)=\min_j\ord(D_{\iota j}(Q))$.
At least one $D_{\iota j}(Q)$ is nonzero, so $u_\iota(Q)\in\Z$.
Using the representatives of the residue classes in $k_{E_0}$, write
\[
 \pi^{-u_\iota(Q)}D_{\iota j}(Q)=b_j+y_j,\qquad b_j\in k_{E_0},\quad \ord y_j\ge1.
\]
For each $j$ attaining the minimum, $b_j\ne0$. We have
\[
 \pi^{-u_\iota(Q)Q}c_\iota(Q)
 =\sum_{j=1}^l C_j b_j^Q+\sum_{j=1}^l C_j y_j^Q .
\]
Put $U_\iota(Q)=\sum_{j=1}^l C_j b_j^Q$.
Since $C_1,\ldots,C_l$ are linearly independent over $k_{E_0}$, we have
$U_\iota(Q)\ne0$. The $D_{\iota j}(Q)$ take only finitely many values
and $b_j^Q\in k_{E_0}$. Hence the set
\[
 \mathcal S=\{(u_\iota(Q),U_\iota(Q)):\iota\in\mathcal I,\ Q=p^m,\ m\in\NN,\ c_\iota(Q)\ne0\}
\]
is finite.

The same basis works for every $\iota$. Taking
$C_*=\max\{0,-\ord C_1,\ldots,-\ord C_l\}$, we obtain
\[
 \ord\varepsilon_\iota(Q)
 =\ord\Bigl(\sum_{j=1}^l C_j y_j^Q\Bigr)
 \ge\min_j\{\ord C_j+Q\ord y_j\}\ge Q-C_* .
\]
Since $\ord=ev$, this proves the bound in \eqref{lead}.
By the finiteness of $\mathcal S$, we may choose $Q_0>0$ such that
$Q_0-C_*>\ord U$ for every $(u,U)\in\mathcal S$.
For $Q\ge Q_0$, we then have
$\ord\varepsilon_\iota(Q)>\ord U_\iota(Q)$, whence
\[
 \ord c_\iota(Q)=u_\iota(Q)Q+\ord U_\iota(Q).
\]
Dividing by $e$ gives the equality in \eqref{lead}.
\end{proof}

\section{Proof of \tm{rep}}\label{repsec}

\begin{proof}[Proof of \tm{rep}]
Throughout the proof, the constants implied by $\asymp$ and $O(\cdot)$ and
the lower bounds required for $H$ depend only on $\alpha,\A,c,C$.
Assume \eqref{match} and \eqref{comp}, and put
\[
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 U_\alpha=\begin{pmatrix}1&0\\\alpha&-1\end{pmatrix},\qquad
 N_{i,j}=M_i J M_j^{\mathsf T}.
\]
For any $2\times2$ matrix $\Gamma$, we have
$\Gamma J\Gamma^{\mathsf T}=(\det\Gamma)J$.
If $a_{i+1}=a_{j+1}$, then by \eqref{matrix} the matrices $M_{i+1}$ and
$M_{j+1}$ are obtained from $M_i$ and $M_j$ by right multiplication by the
same matrix, whose determinant is $-1$. Hence $N_{i+1,j+1}=-N_{i,j}$.
Repeating this argument, we get
\begin{equation}\label{slide}
 N_{i+\ell,j+\ell}=(-1)^\ell N_{i,j}.
\end{equation}

Define $X,Y,Z,W\in\Ki$ by
\begin{equation}\label{forms}
 \begin{pmatrix}X&Z\\Y&W\end{pmatrix}=U_\alpha N_{i,j} U_\alpha^{\mathsf T}.
\end{equation}
Since $U_\alpha^2=I$ and $|\alpha|<1$, the linear map
$N\mapsto U_\alpha NU_\alpha^{\mathsf T}$ is an involution, and all its
coefficients belong to $\mathcal O_\infty$.
By \eqref{tails},
\[
 U_\alpha M_n=\begin{pmatrix}q_n&q_n\gamma_n\\ \delta_n&-\delta_n\beta_n\end{pmatrix}.
\]
Computing $(U_\alpha M_i)J(U_\alpha M_j)^{\mathsf T}$, we obtain
\begin{equation}\label{yz}
 \begin{aligned}
 X&=q_iq_j(\gamma_j-\gamma_i),&
 Y&=\delta_i q_j(\beta_i+\gamma_j),\\
 Z&=-q_i\delta_j(\beta_j+\gamma_i),&
 W&=\delta_i\delta_j(\beta_i-\beta_j).
 \end{aligned}
\end{equation}

For distinct $P_1,P_2\in\A$, put
$\kappa(P_1,P_2)=\dd P_1+\dd P_2-\dd(P_1-P_2)$.
Then $1\le\kappa(P_1,P_2)\le2d_0$.
At the left end of the repeated word, we have
\[
 \gamma_j-\gamma_i=\gamma_i\gamma_j(a_i-a_j+\gamma_{i-1}-\gamma_{j-1}).
\]
Since $|a_i-a_j|\ge1$ and $|\gamma_{i-1}-\gamma_{j-1}|<1$, we get
$v(\gamma_j-\gamma_i)=\kappa(a_i,a_j)$.
To compute $v(W)$, we use the right end of the word.
By \eqref{slide} and \eqref{forms}, replacing $i,j$ by
$i+\ell,j+\ell$ multiplies $W$ by $(-1)^\ell$ and thus leaves
$v(W)$ unchanged. The letters immediately following the two
occurrences are distinct, so
\[
 |\beta_{i+\ell}-\beta_{j+\ell}|=|a_{i+\ell+1}-a_{j+\ell+1}| .
\]
Using \eqref{tails}, \eqref{yz} and $|\beta_n|>1>|\gamma_m|$, we obtain
\begin{equation}\label{vals}
 \begin{aligned}
 v(X)&=-D_i-D_j+\kappa(a_i,a_j),&v(Y)&=D_i-D_j,\\
 v(W)&=D_i+D_j+2E+\kappa(a_{i+\ell+1},a_{j+\ell+1}),&v(Z)&=D_j-D_i .
 \end{aligned}
\end{equation}

Each of $D_i,D_j-D_i,E$ lies between $cH$ and $d_0CH$. Hence
\[
 \max_{V\in\{X,Y,Z,W\}}\{-v(V)\}=D_i+D_j+O(1)\asymp H,\qquad
 v(X)+v(Y)+v(Z)+v(W)\ge 2E\ge2cH .
\]

To apply \lm{height}, we need a polynomial vector. Reading the
entries of $N_{i,j}$ column by column gives
\[
 N_{i,j}=\begin{pmatrix}x_1&x_3\\x_2&x_4\end{pmatrix},\qquad
 \xx=\begin{pmatrix}x_1\\x_2\\x_3\\x_4\end{pmatrix}
 =\begin{pmatrix}
 q_iq_{j-1}-q_{i-1}q_j\\
 p_iq_{j-1}-p_{i-1}q_j\\
 q_ip_{j-1}-q_{i-1}p_j\\
 p_ip_{j-1}-p_{i-1}p_j
 \end{pmatrix}.
\]
For $\mathbf z=(z_1,z_2,z_3,z_4)^{\mathsf T}$, define
\[
 \begin{aligned}
 L_1(\mathbf z)&=z_1,&
 L_2(\mathbf z)&=\alpha z_1-z_2,\\
 L_3(\mathbf z)&=\alpha z_1-z_3,&
 L_4(\mathbf z)&=\alpha^2 z_1-\alpha z_2-\alpha z_3+z_4.
 \end{aligned}
\]
By \eqref{forms},
\[
 L_1(\xx)=X,\qquad L_2(\xx)=Y,\qquad L_3(\xx)=Z,\qquad L_4(\xx)=W.
\]
Since $N_{i,j}$ is invertible, $\xx\ne0$. The coefficients of the
forms are algebraic over $K$ because $\alpha$ is algebraic over $K$.
By the remark after \eqref{forms}, the coefficient matrix $M$ of
$L_1,\ldots,L_4$ satisfies $M^2=I$ and has entries in $\mathcal O_\infty$.
Thus $M^{-1}=M$, and the forms are linearly independent over $\Ki$.
The bounds in \eqref{vals} give \eqref{gain} with $R=H$,
$\delta_1=c$, $\delta_2=3d_0C$ and $\delta_3=2c$. Indeed,
$-v(Y)=D_j-D_i\ge cH$ and $D_i+D_j\le3d_0CH$.

Apply \lm{height} with $n=4$. For sufficiently large $H$, choose
$Q=p^m\asymp H$ and $s$ as in \eqref{rel}.
Denote the entries of the nonzero row $c^{(s)}(Q)$, in order, by
$c_X(Q),c_Y(Q),c_Z(Q),c_W(Q)$. Then \eqref{rel} becomes
\[
 c_X(Q)X+c_Y(Q)Y+c_Z(Q)Z+c_W(Q)W=0.
\]
For $V\in\{X,Y,Z,W\}$, let $\iota=(s,V)$ with the coordinates
labelled in this order. If $c_V(Q)=c_\iota(Q)\ne0$, then
\eqref{lead} gives
\[
 v(c_V(Q))=\sigma_V Q+v(U_\iota(Q)),\qquad \sigma_V=\frac{u_\iota(Q)}e .
\]
Since $(u_\iota(Q),U_\iota(Q))$ belongs to the finite set $\mathcal S$
of \lm{row}, the numbers $\sigma_V$ range over a finite set of
rational numbers and $v(U_\iota(Q))$ is bounded independently of
$s,V,Q$.

By \eqref{vals}, all four values $X,Y,Z,W$ are nonzero. Since the
nonzero terms $c_V(Q)V$ in \eqref{rel} sum to zero, at least two of
them attain the least valuation. Choose two such terms
and denote the corresponding values by $V_1,V_2$ in the order
$X,Y,Z,W$. Let $r$ be the position of $(V_1,V_2)$ in the list
\[
 (X,Y),\quad (X,Z),\quad (Y,Z),\quad (Z,W),\quad (Y,W),\quad (X,W).
\]
By \eqref{vals}, for the same index $r$ in \eqref{six} we have
\[
 2\Delta_r+O(1)=v(V_2)-v(V_1)
 =v(c_{V_1}(Q))-v(c_{V_2}(Q))=(\sigma_{V_1}-\sigma_{V_2})Q+O(1).
\]
Put $\rho=(\sigma_{V_1}-\sigma_{V_2})/2$. There is a positive
constant $C'$ depending only on $\alpha,\A,c,C$ such that
\[
 |\Delta_r-\rho Q|\le C'.
\]
For sufficiently large $H$, we have
$\rho Q\ge\Delta_r-C'\ge cH-C'>0$, so $\rho>0$.
Since there are only finitely many possible values of $\sigma_V$,
there are only finitely many possible values of $\rho$.
\end{proof}

In Section~\ref{autosec} we shall find repetitions on a sequence
of scales in geometric progression. The following consequence of
\tm{rep} relates the common ratio to the characteristic.

\begin{lem}\label{geom}
Suppose that $\alpha$ is algebraic over $K$. Fix a real number $u>1$
and constants $0<c<C$. Suppose that for each sufficiently large
integer $k$ we have a triple $(i_k,j_k,\ell_k)$ satisfying
\eqref{match} and \eqref{comp} with $H=u^k$.
Assume that the corresponding sums in \eqref{six} satisfy
\[
 \lim_{k\to\infty}\frac{\Delta_r(k)}{u^k}=\lambda_r>0
\]
for all $r=1,\ldots,6$. Then there exist positive integers $s,t$
such that $u^s=p^t$.
\end{lem}

\begin{proof}
By \tm{rep}, for every sufficiently large $k$ there exist
$r=r(k)$, $\rho=\rho(k)\in\Lambda$ and $m=m(k)\in\NN$ such that
\[
 \frac{u^k}{p^{m(k)}}=\frac{\rho(k)}{\lambda_{r(k)}}+o(1).
\]
Here we have used the convergence of all six normalized sums and
$p^{m(k)}\asymp u^k$. Thus every subsequential limit of
$(k\log_p u)$ in $\R/\Z$ is the residue class of
$\log_p(\rho/\lambda_r)$ for some $\rho\in\Lambda$ and
$r\in\{1,\ldots,6\}$. By compactness, there is at least one such
limit $y$. Shifting the indices of a subsequence converging to $y$
by $n$ shows that $y+n\log_p u$ is also a subsequential limit
for every $n\in\NN$. Since there are only finitely many such limits,
two of these points coincide. Hence $s\log_p u=t\in\Z_{>0}$ for
some positive integer $s$, and $u^s=p^t$.
\end{proof}

\section{Proof of \tm{A}}\label{autosec}

We prove \tm{A} by applying \lm{geom} to repetitions in an automatic
sequence. We first specify how the automaton reads the digits of
an integer.

\begin{defn}\label{automatic}
Let $b\ge2$ be an integer and put $\Sigma_b=\{0,1,\ldots,b-1\}$.
A \emph{deterministic finite automaton with output} is a sextuple
\[
 \mathcal M=(S,\Sigma_b,\delta,s_0,\mathcal B,\tau),
\]
where $S$ is a finite set of states, $\Sigma_b$ is the input alphabet,
$\delta\colon S\times\Sigma_b\to S$ is the transition function,
$s_0\in S$ is the initial state, $\mathcal B$ is a finite output
alphabet and $\tau\colon S\to\mathcal B$ is the output function.

For a state $s\in S$ and a finite word $w$ over $\Sigma_b$, let
$\delta(s,w)$ denote the state reached by starting at $s$ and
reading $w$ from left to right. Formally, we define $\delta(s,w)$
recursively by
\[
 \delta(s,\varepsilon)=s,\qquad
 \delta(s,wr)=\delta(\delta(s,w),r)
\]
for every finite word $w$ and every digit $r\in\Sigma_b$, where
$\varepsilon$ is the empty word.

For a positive integer $n$, write $n=\sum_{i=0}^m w_i b^i$ with
$w_i\in\Sigma_b$ and $w_m\ne0$, and put $W_n=w_mw_{m-1}\cdots w_0$.
Let $W_0$ be the one-letter word $0$.
An infinite word $\mathbf a=a_1a_2\cdots$ over $\mathcal B$ is
\emph{$b$-automatic} if there exists such an automaton $\mathcal M$ for which
\[
 a_{n+1}=\tau\bigl(\delta(s_0,W_n)\bigr)
\]
for every integer $n\ge0$.
\end{defn}

We may assume that $\delta(s_0,0)=s_0$. Indeed, add a new initial
state $s_*$ with $\tau(s_*)=a_1$ and set
\[
 \delta(s_*,0)=s_*,\qquad
 \delta(s_*,r)=\delta(s_0,r)\quad(1\le r<b).
\]
This does not change the sequence, and any number of leading zeros
can now be added to $W_n$ without affecting the output.

For the rest of this section, let $\mathbf a$ be a $b$-automatic
sequence over $\A$ that is not ultimately periodic. Fix an automaton
$\mathcal M$ generating $\mathbf a$ with output alphabet $\mathcal B=\A$ and
$\delta(s_0,0)=s_0$. Write $s(n)=\delta(s_0,W_n)$.
For $s\in S$ and $k\ge0$, let
$\mathcal W_k(s)$ be the word obtained by listing the outputs
$\tau(\delta(s,w))$ as $w$ runs through the words of length $k$
over $\Sigma_b$ in lexicographic order.
Thus $\mathcal W_0(s)=\tau(s)$. Appending the $b^k$ words of length
$k$ to $W_n$ in this order gives the base-$b$ expansions of
$nb^k,\ldots,(n+1)b^k-1$, possibly with leading zeros. Hence
\[
 \mathcal W_k(s(n))=a_{nb^k+1}\cdots a_{(n+1)b^k}.
\]
Grouping words of length $k+1$ by their first digit gives a recurrence
for these blocks. We have
\begin{equation}\label{blocks}
 \begin{aligned}
 \mathcal W_{k+1}(s)&=\mathcal W_k(\delta(s,0))\cdots\mathcal W_k(\delta(s,b-1)),\\
 \mathbf a&=\mathcal W_k(s(0))\mathcal W_k(s(1))\cdots .
 \end{aligned}
\end{equation}

Using \eqref{blocks}, we now choose repetitions as required in \lm{geom}.

\begin{lem}\label{repeat}
Let $b\ge2$ be an integer and let $\A$ be a finite set of nonconstant
polynomials in $\F_q[T]$. Suppose that $\mathbf a=a_1a_2\cdots$ is
a $b$-automatic sequence over $\A$ that is not ultimately periodic.
There exist integers $k_0\ge0$, $h\ge1$ and constants $0<c<C$ with
the following property.

Put $H_n=b^{k_0+nh}$. For each integer $n\ge0$, we can choose a
triple $(i_n,j_n,\ell_n)$ satisfying \eqref{match} in $\mathbf a$
and \eqref{comp} with $H=H_n$. The triples can be chosen so that
the corresponding sums $\Delta_1(n),\ldots,\Delta_6(n)$ in
\eqref{six} satisfy
\[
 \lim_{n\to\infty}\frac{\Delta_r(n)}{H_n}=\lambda_r>0
\]
for every $r=1,\ldots,6$.
\end{lem}

\begin{proof}
Let $\mathcal P_k$ be the partition of $S$ in which $s,t$ belong
to the same class if and only if $\mathcal W_k(s)=\mathcal W_k(t)$.
By \eqref{blocks}, we have $\mathcal W_{k+1}(s)=\mathcal W_{k+1}(t)$
if and only if
\[
 \mathcal W_k(\delta(s,r))=\mathcal W_k(\delta(t,r))
 \qquad(0\le r<b).
\]
Thus $\mathcal P_k$ determines $\mathcal P_{k+1}$.
Since $S$ has only finitely many partitions, there exist integers
$k_0\ge0$ and $h\ge1$ such that
$\mathcal P_{k_0+nh}=\mathcal P_{k_0}$ for every $n\ge0$.
Denote the corresponding equivalence relation by $\sim$ and put
\[
 k=k_0+nh,\qquad H_n=b^k,\qquad V_n(s)=\mathcal W_k(s).
\]

\subsubsection*{Choice of repetitions}
For $t\ge0$, let $v_t=[s(t)]_{\sim}\in\mathcal P_{k_0}$.
If $(v_t)_{t\ge0}$ were ultimately periodic, replacing each class
by its word $V_0(s)$ would give an ultimately periodic word
$\mathbf a$, a contradiction. Among any $\#S+1$ consecutive terms
of $(v_t)_{t\ge0}$, two are equal. Thus for some $1\le d\le\#S$
we have $v_t=v_{t+d}$ for infinitely many $t$.
Since $(v_t)_{t\ge0}$ is not ultimately periodic, we also have
$v_t\ne v_{t+d}$ for infinitely many $t$. We may therefore choose
$u\ge2$ and $m\ge1$ such that
\[
 v_{u-1}\ne v_{u+d-1},\qquad
 v_t=v_{t+d}\quad(u\le t<u+m),\qquad
 v_{u+m}\ne v_{u+d+m}.
\]

Compare the blocks $V_n(s(t))$ and $V_n(s(t+d))$.
Let $l_n^-$ be the length of their longest common suffix for
$t=u-1$, and let $l_n^+$ be the length of their longest common
prefix for $t=u+m$. Extending the $m$ matching blocks to the left
and to the right, we obtain a triple
\[
 i_n=uH_n-l_n^-,\qquad j_n=(u+d)H_n-l_n^-,\qquad \ell_n=mH_n+l_n^-+l_n^+
\]
satisfying \eqref{match}. Since $0\le l_n^-,l_n^+<H_n$, $u\ge2$ and
$j_n-i_n=dH_n$, condition \eqref{comp} holds with $H=H_n$, $c=1$
and $C=\max\{u,d,m+2\}$.

\subsubsection*{Recurrences for the sums of degrees}
We normalize all sums of degrees by dividing by $H_n$ and take the
sum for the empty word to be zero. Denote the normalized sum for
$V_n(s)$ by $F_n(s)$. For $s\not\sim t$, let $P_n(s,t)$ and $S_n(s,t)$
be the normalized sums for the longest common prefix and suffix of
$V_n(s)$ and $V_n(t)$, respectively.

For $0\le r<b^h$, let $W_{r,h}$ be the word obtained by
adding leading zeros to $W_r$ to give it length $h$. For $s\in S$,
put $s^{(r)}=\delta(s,W_{r,h})$. Then
\[
 V_{n+1}(s)=V_n(s^{(0)})\cdots V_n(s^{(b^h-1)}).
\]
If $s\not\sim t$, then $V_{n+1}(s)\ne V_{n+1}(t)$, so there is
at least one $r$ with $s^{(r)}\not\sim t^{(r)}$.
The least and greatest such indices $r_-$ and $r_+$ depend on $s$ and
$t$ but not on $n$. The longest common prefix consists of all the blocks with
$r<r_-$ followed by the longest common prefix of
$V_n(s^{(r_-)})$ and $V_n(t^{(r_-)})$. Arguing similarly for the
suffix and using $H_{n+1}=b^hH_n$, we obtain
\begin{equation}\label{recwords}
 \begin{aligned}
 b^h F_{n+1}(s)&=\sum_{r=0}^{b^h-1} F_n(s^{(r)}),\\
 b^h P_{n+1}(s,t)&=\sum_{r<r_-} F_n(s^{(r)})+P_n(s^{(r_-)},t^{(r_-)}),\\
 b^h S_{n+1}(s,t)&=\sum_{r>r_+} F_n(s^{(r)})+S_n(s^{(r_+)},t^{(r_+)}).
 \end{aligned}
\end{equation}

Put $I=\{(s,t)\in S^2\mid s\not\sim t\}$. Fix an ordering of $S$
and an ordering of $I$, and form the column vector
\[
 z_n=
 \begin{pmatrix}
 (F_n(s))_{s\in S}\\
 (P_n(s,t))_{(s,t)\in I}\\
 (S_n(s,t))_{(s,t)\in I}
 \end{pmatrix}
 \in\R^{\#S+2\#I}.
\]
We can write \eqref{recwords} as $z_{n+1}=Gz_n$, where $G$ is a
fixed nonnegative matrix with row sums at most $1$.
Since $\|G^n\|_\infty\le1$ for all $n$, every eigenvalue has modulus
at most $1$, and every Jordan block corresponding to an eigenvalue
of modulus $1$ has size $1$.

Let $\omega$ be an eigenvalue of $G$ with $|\omega|=1$ and let $x$
be a corresponding eigenvector. Choose $i$ with $|x_i|=\max_j|x_j|$.
Since $Gx=\omega x$,
\[
 |x_i|=\left|\sum_j G_{ij}x_j\right|\le\sum_j G_{ij}|x_j|\le |x_i| .
\]
Equality throughout implies that the $i$th row sums to $1$ and
$x_j=\omega x_i$ whenever $G_{ij}>0$. Each such $j$ again satisfies
$|x_j|=\max_k|x_k|$. Repeatedly choosing a positive entry in the
current row, we find that some index $i'$ must recur, say after
$g\ge1$ steps. Then $x_{i'}=\omega^g x_{i'}$ and $x_{i'}\ne0$, so
$\omega^g=1$. Choose a positive integer
$L$ such that $\omega^L=1$ for every eigenvalue $\omega$ of modulus
$1$. Then $G^{Ln}$ converges as $n\to\infty$.

For the repeated word, put $E_n=D_{i_n+\ell_n}-D_{i_n}$. Write
$P_n^+=P_n(s(u+m),s(u+d+m))$ and $S_n^-=S_n(s(u-1),s(u+d-1))$.
The prefixes of lengths $i_n$ and $j_n$ both end $l_n^-$ letters
before a block boundary. The two omitted suffixes are identical,
so their contributions cancel in $D_{j_n}-D_{i_n}$. Thus
\[
 \begin{aligned}
 \frac{D_{i_n}}{H_n}&=\sum_{0\le t<u}F_n(s(t))-S_n^-,&
 \frac{D_{j_n}-D_{i_n}}{H_n}&=\sum_{u\le t<u+d}F_n(s(t)),\\
 \frac{E_n}{H_n}&=S_n^-+\sum_{u\le t<u+m}F_n(s(t))+P_n^+ .
 \end{aligned}
\]
Since $z_{Ln}=G^{Ln}z_0$ converges, it follows from \eqref{six}
that each $\Delta_r(n)/H_n$ converges as $n$ tends to infinity
through multiples of $L$. All six limits are positive by \eqref{comp},
since each letter has positive degree. Finally,
$H_{Ln}=b^{k_0+n(Lh)}$, so we replace $h$ by $Lh$ and relabel
$(i_{Ln},j_{Ln},\ell_{Ln})$ as $(i_n,j_n,\ell_n)$.
\end{proof}

\begin{proof}[Proof of \tm{A}]
Since $\mathbf a$ is $b$-automatic, its terms belong to a finite set
$\A$ of nonconstant polynomials. Suppose that $\alpha$ is algebraic over
$K$. For the repetitions chosen in \lm{repeat}, we have
\[
 H_n=b^{k_0}b^{hn},\qquad
 \lim_{n\to\infty}\frac{\Delta_r(n)}{b^{hn}}=b^{k_0}\lambda_r>0
 \qquad(r=1,\ldots,6).
\]
Replacing $c,C$ in \eqref{comp} by $b^{k_0}c,b^{k_0}C$, respectively,
we can apply \lm{geom} with $u=b^h$ and $H=b^{hn}$. Hence $b^{hs}=p^t$ for some
positive integers $s,t$, contrary to the multiplicative independence
of $b$ and $p$.
\end{proof}

\section*{AI disclosure}
The author asked GPT-6.3 Astra in Codex to explore applications of
the Subspace Theorem in positive characteristic~\cite{Bell,BuHu}.
GPT-6.3 Astra conducted the literature
search, developed the proofs, and drafted and revised the manuscript.
Opus 5.6 in Claude Code also revised the manuscript.
The author reviewed the text of the manuscript and personally checked
all the proofs. The author takes full responsibility for the contents
of this paper.

\end{document}